\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\KK}{\overline{K}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\perm}{\operatorname{perm}}
\renewcommand{\det}{\operatorname{det}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\chow}{\operatorname{ChowRank}}
\newcommand{\bchow}{\underline{\operatorname{ChowRank}}}
\newcommand{\br}{\underline{R}}
\newcommand{\bwr}{\underline{\mathrm{WR}}}
\newcommand{\Op}{\mathcal{D}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\DD}{\mathfrak{D}}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\hypersetup{
  pdftitle={The Chow Rank of the Permanent: Barriers, Border Ranks, and Asymptotic Rigidity},
  pdfauthor={Rongyu Xu}
}

\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=3pt}
\begin{document}

\begin{center}
{\LARGE\bfseries The Chow Rank of the Permanent:\\[3pt]
Barriers, Border Ranks, and Asymptotic Rigidity\par}
\medskip
{\large Rongyu Xu\par}
\smallskip
{\small Johns Hopkins University \textperiodcentered{} \texttt{rxu37@jh.edu} \textperiodcentered{} ORCID: \href{https://orcid.org/0009-0000-1463-0386}{0009-0000-1463-0386}\par}
\smallskip
{\small 23 December 2026 \textperiodcentered{} License: \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
\end{center}

\begin{abstract}
How many products of linear forms are needed to write the permanent
\(\operatorname{perm}_n\) of an \(n\times n\) matrix, namely its Chow rank
\(\operatorname{ChowRank}_K(\operatorname{perm}_n)\)? Over any field \(K\) of
characteristic zero, Glynn's signed polarization expresses
\(\operatorname{perm}_n\) as a sum of \(2^{n-1}\) products of \(n\) linear
forms, whereas classical partial-derivative flattenings prove only
\(\binom{n}{\lfloor n/2\rfloor}\sim \sqrt{2/(\pi n)}\,2^n\).
This expository guide surveys a six-paper series (alongside a prior study of
orders \(3\le n\le 10\) and three companion papers on determinantal complexity,
quantum \(q\)-permanents, and a sharp joint Carlen--Lieb--Loss inequality)
organized around five main themes:
(1)~structural barriers showing that closed certificates must transfer to the
border tensor rank of the permanent tensor reaching \(2^{n-1}\), while
bounded-bandwidth coupled flattenings, low-box Young flattenings, low-degree
gradient certificates, and arbitrary residual-linear (or cost-bounded) local multipliers provably fail to reach
\(2^{n-1}\);
(2)~exact border Chow and border tensor ranks \(4\), \(8\), and \(16\) at
orders \(n=3,4,5\); (3)~explicit all-order tower-free lower bounds
\(\operatorname{ChowRank}_K(\operatorname{perm}_n)/2^{n-1}>1-7.68/\sqrt{n}\)
(\(n\ge 2\)) and \(>0.75019\) (\(n\ge 200\)); (4)~exact equality
\(\operatorname{ChowRank}_K(\operatorname{perm}_n)=2^{n-1}\), minimal-length
uniqueness, and first-derivative cover rigidity for all sufficiently large
\(n\); and (5)~strict separation
\(\operatorname{ChowRank}_K(\operatorname{det}_n)>2^{n-1}\) for the determinant
\(\operatorname{det}_n\) in all orders \(n\ge 3\),
\(10\le\operatorname{ChowRank}_K(\operatorname{det}_4)\le 12\), and a dual
biaxial Clifford explanation of why \(\operatorname{perm}_n\) escapes the
determinant bound. Worked examples, a glossary of recurring notions, and a
summary of verification boundaries complete the guide.
\end{abstract}



\section{The Question in One Formula}

Let \(K\) be a field of characteristic zero, and let \(X=(x_{ij})_{1\le i,j\le n}\)
be an \(n\times n\) matrix of commuting indeterminates. The \emph{permanent}
\[
  P_n(X) := \perm_n(X) = \sum_{\pi\in S_n} \prod_{i=1}^n x_{i,\pi(i)}
\]
resembles the determinant without signs, yet algebraically it behaves far more
rigidly. Expanding the definition takes \(n!\) monomials. Two classical
identities reduce this exponentially: Ryser's inclusion--exclusion
formula~\cite{Ryser} writes \(P_n\) as a sum of \(2^n-1\) products of linear
forms, and Glynn's signed polarization~\cite{Glynn} halves the count to
\(G_n:=2^{n-1}\):
\begin{equation}\label{eq:glynn}
  \perm_n(X)
  = \frac{1}{2^{n-1}}
    \sum_{\substack{\varepsilon\in\{\pm 1\}^n\\\varepsilon_1=1}}
    \Bigl(\prod_{i=1}^n \varepsilon_i\Bigr)
    \prod_{j=1}^n \Bigl(\sum_{i=1}^n \varepsilon_i x_{ij}\Bigr).
\end{equation}
For \(n=2\) and \(n=3\), \eqref{eq:glynn} reads explicitly
\begin{align*}
  P_2 &= \tfrac{1}{2}(x_{11}+x_{21})(x_{12}+x_{22})
       - \tfrac{1}{2}(x_{11}-x_{21})(x_{12}-x_{22}),\\
  P_3 &= \tfrac{1}{4}\bigl[
         (x_{11}+x_{21}+x_{31})(x_{12}+x_{22}+x_{32})(x_{13}+x_{23}+x_{33})\\
      &\qquad -(x_{11}+x_{21}-x_{31})(x_{12}+x_{22}-x_{32})(x_{13}+x_{23}-x_{33})\\
      &\qquad -(x_{11}-x_{21}+x_{31})(x_{12}-x_{22}+x_{32})(x_{13}-x_{23}+x_{33})\\
      &\qquad +(x_{11}-x_{21}-x_{31})(x_{12}-x_{22}-x_{32})(x_{13}-x_{23}-x_{33})
         \bigr].
\end{align*}
In~\eqref{eq:glynn}, each linear factor depends only on a single column of
\(X\), and every summand uses a fixed \(\pm 1\) sign pattern. A natural
question immediately arises: \emph{if we drop every symmetry and column
restriction, can a sum of products of arbitrary linear forms in all \(n^2\)
variables represent \(\perm_n\) in fewer than \(2^{n-1}\) terms?}

\begin{definition}[Four ranks attached to the permanent]
Let \(V=\Span_K\{x_{ij}:1\le i,j\le n\}\) and let \(\KK\) be an algebraic
closure of \(K\).
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The \emph{ordinary exact Chow rank} (or product rank)
  \(\chow_K(P_n)\) is the smallest integer \(m\ge 1\) such that
  \begin{equation}\label{eq:chow}
    P_n(X) = \sum_{i=1}^m c_i \prod_{s=1}^n \ell_{is}
  \end{equation}
  for some scalars \(c_i\in K\) and linear forms \(\ell_{is}\in V\).
  In particular, \emph{no restriction} is imposed on the \(\ell_{is}\): factors
  may mix all \(n^2\) matrix entries arbitrarily, repeat or be linearly
  dependent within a summand, and share factors across distinct summands.
  \item Let \(\Sigma_m^0\subset S^n(V_{\KK})\) be the set of sums of at most
  \(m\) products of \(n\) linear forms over \(\KK\), and let
  \(\Sigma_m:=\overline{\Sigma_m^0}\) be its Zariski closure. The \emph{border
  Chow rank} is
  \[
    B_n := \bchow_K(P_n) := \min\{m\ge 1 : P_n \in \Sigma_m\}.
  \]
  Geometrically, \(P_n\in\Sigma_m\) means \(P_n\) lies in the Zariski closure
  of sums of \(m\) products (equivalently, it is a limit along a polynomial or
  valuation curve with possibly canceling poles).
  \item Viewing \(P_n\) as the multilinear permanent tensor
  \(T_n=\sum_{\pi\in S_n} e_{\pi(1)}\otimes\cdots\otimes e_{\pi(n)}
  \in (K^n)^{\otimes n}\), its \emph{tensor rank} \(R_K(T_n)\) restricts
  \eqref{eq:chow} to \emph{column-separated} linear forms (the \(s\)-th factor
  uses only column~\(s\)), and its \emph{border tensor rank} \(\br_K(T_n)\)
  takes the Zariski closure of that smaller locus.
  \item Finally, the \emph{border Waring rank} \(\bwr_K(P_n)\) is the smallest
  integer \(k\ge 1\) such that \(P_n\) lies in the Zariski closure (over \(\KK\)) of
  the set of all sums of at most \(k\) pure \(n\)-th powers \(\ell^n\)
  (\(\ell\in V_{\KK}\)).
\end{enumerate}
\end{definition}

Because every column-separated decomposition is an unrestricted Chow
decomposition, and every product \(\ell_1\cdots\ell_n\) expands by Fischer's
identity~\cite{Fischer} into \(2^{n-1}\) pure \(n\)-th powers, these invariants
always obey the chain
\begin{equation}\label{eq:hierarchy}
  \left\lceil\frac{\bwr_K(P_n)}{2^{n-1}}\right\rceil
  \;\le\; \bchow_K(P_n)
  \;\le\; \min\bigl(\chow_K(P_n),\,\br_K(T_n)\bigr)
  \;\le\; R_K(T_n)
  \;\le\; 2^{n-1}.
\end{equation}
For the determinant, the Chow geometry behaves very differently: \(\det_n\)
admits no Glynn-style \(2^{n-1}\) polarization, and in fact
\(\chow_K(\det_n)>2^{n-1}\) for every \(n\ge 3\)~\cite{CompanionDet} (starting
from \(\chow_{\CC}(\det_3)=5\)~\cite{IltenTeitler}, and giving
\(10\le\chow_K(\det_4)\le 12\)), even though in unrestricted arithmetic
circuits \(\det_n\) has polynomial size. For the permanent, by contrast,
Glynn's \(2^{n-1}\) turns out to be rigid.

\paragraph{Purpose and scope of this overview.}
The six companion manuscripts in this
series~\cite{CompanionLargeN,CompanionLocal,CompanionBorder,CompanionBarriers,CompanionAllN,CompanionDet}
span over two hundred and twenty pages (alongside the prior low-order
study~\cite{CompanionP310}) of multilinear algebra, algebraic geometry,
spectral graph theory, and formal verification. This companion article is an
\emph{expository guide} rather than a replacement for those proofs: a general
mathematician should not have to read eighty-five pages of lemmas to see why
classical rank methods stall, what mechanisms replace them, and where the main
theorems and open problems stand. We work out small cases (\(n=3,4\))
explicitly, collect recurring technical terms in a glossary
(Section~\ref{sec:glossary}), and point to the companion manuscripts for
complete proofs. Three further companion
works~\cite{CompanionJu,CompanionQPerm,CompanionCLL} extend the program to
exact determinantal and Pfaffian complexity of universal sums of products of
linear forms, super-exponential border Chow ranks of inversion-weighted
\(q\)-permanents over arbitrary fields, and a sharp all-order complex joint
Carlen--Lieb--Loss inequality.

\section{Why Classical Lower Bounds Stall at \texorpdfstring{\(\binom{n}{\lfloor n/2\rfloor}\)}{C(n,floor(n/2))}}

Before describing what works, it helps to see the exact wall that limited
unrestricted Chow rank lower bounds for nearly three decades.

\subsection{The partial-derivative / catalecticant method}

Let \(S=K[\partial_{rc}:1\le r,c\le n]=\bigoplus_{j\ge 0}S_j\) act on \(K[X]\)
by constant-coefficient partial differentiation. For any homogeneous polynomial
\(F\) of degree~\(n\) and any \(0\le j\le n\), let
\(\Op_j(F):=\{D(F):D\in S_j\}\) be the space of its \(j\)-th order partial
derivatives.
\begin{itemize}
  \item \emph{Single product ceiling:} By Leibniz's rule, differentiating a
  single product \(F=\ell_1\cdots\ell_n\) of \(n\) linear forms \(j\) times
  produces a linear combination of the \(\binom{n}{j}\) subproducts obtained by
  deleting \(j\) of the \(n\) factors. Hence
  \(\dim_K \Op_j(\ell_1\cdots\ell_n) \le \binom{n}{j}\).
  \item \emph{Permanent target dimension:} Differentiating \(P_n\) twice in the
  same row or column gives zero, whereas differentiating along any matching
  inside a \(j\times j\) submatrix \(R\times C\) produces the complementary
  \((n-j)\times(n-j)\) subpermanent \(\perm(\bar{R}\times\bar{C})\). Distinct
  complementary subpermanents have disjoint monomial supports and are therefore
  linearly independent~\cite{NisanWigderson,Shafiei}. Thus
  \begin{equation}\label{eq:perm-dim}
    \dim_K \Op_j(P_n) = \binom{n}{j}^2.
  \end{equation}
\end{itemize}
Because \(\Op_j\bigl(\sum_{i=1}^m F_i\bigr)\subseteq\sum_{i=1}^m\Op_j(F_i)\),
subadditivity of dimension immediately gives
\begin{equation}\label{eq:nw}
  \bchow_K(P_n) \;\ge\; \max_{0\le j\le n} \frac{\binom{n}{j}^2}{\binom{n}{j}}
  = \binom{n}{\lfloor n/2\rfloor}
  \;\sim\; \sqrt{\frac{2}{\pi n}}\,2^n.
\end{equation}
Two features of~\eqref{eq:nw} stand out:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item It holds even for \emph{border} Chow rank, because
  \(\dim\Op_j(F)\le r\) is defined by the vanishing of \((r+1)\times(r+1)\)
  minors of the \(j\)-th \emph{catalecticant matrix} \(C^{(j,n-j)}_F\), a
  Zariski-closed condition.
  \item Yet compared to Glynn's \(2^{n-1}\), it loses an entire factor of
  \(\Theta(\sqrt{n})\). At \(n=3,4,5,6\), \eqref{eq:nw} gives only
  \(3,6,10,20\) against the Glynn values \(4,8,16,32\).
\end{enumerate}

\subsection{A first jump past the wall: the common quadric trick}

Why did~\eqref{eq:nw} lose \(\sqrt{n}\)? Because it inspected only \emph{one
layer} \(j=\lfloor n/2\rfloor\) at a time, discarding all other degrees.
Summing dimensions over \emph{all even layers} (or all odd layers) at once
matches~\eqref{eq:nw} at \(n=2\), strictly breaks~\eqref{eq:nw} for every
\(n\ge 3\), and reaches \(2^{n-1}/\sqrt{2}\)~\cite{CompanionAllN}.

\begin{example}[How \(P_3\) jumps from \(3\) to \(4\) and \(P_4\) from \(6\) to \(8\)]\label{ex:n3-quadric}
Consider the annihilator ideal \(\Ann(P_n)=\{f\in S : f(P_n)=0\}\). Its
degree-\(2\) piece \(\Ann(P_n)_2\) is spanned by all repeated-row operators
\(\partial_{rc}\partial_{rc'}\), repeated-column operators
\(\partial_{rc}\partial_{r'c}\), and \(2\times 2\) diagonal differences
\(\partial_{r_1c_1}\partial_{r_2c_2}-\partial_{r_1c_2}\partial_{r_2c_1}\).
Suppose \(P_n=\sum_{i=1}^m c_i\prod_{s=1}^n\ell_{is}\) is an \emph{exact}
decomposition with all \(c_i\neq 0\) and all \(\ell_{is}\neq 0\). For each
parent \(i\), differentiation induces a graded ring homomorphism
\(\rho_i:S\to E_i:=K[z_1,\dots,z_n]/(z_s^2)\) sending
\(\partial_{rc}\mapsto\sum_s([x_{rc}]\ell_{is})z_s\).

Fix a parity \(\epsilon\in\{0,1\}\). Choosing a single generic quadratic
operator \(q\in\Ann(P_n)_2\) (\cite[Lemma~1]{CompanionAllN}) that acts on every
step \((E_i)_j\to(E_i)_{j+2}\) with maximal rank
\(\min\bigl(\binom{n}{j},\binom{n}{j+2}\bigr)\) (injective below the middle and
surjective above) forces a global linear coupling across all layers of
parity~\(\epsilon\) simultaneously (because \(q\) lies in \(\Ann(P_n)\)): once
we account for multiplication by \(q\), each summand contributes at most
\(\max_{j\equiv\epsilon}\binom{n}{j}\) net independent dimensions across the
entire parity class. Summing over \(j\equiv\epsilon\pmod 2\) yields
(\cite[Theorem~3]{CompanionAllN}):
\[
  \chow_K(P_n) \;\ge\; D_n := \max_{\epsilon\in\{0,1\}}
  \left\lceil\frac{\sum_{j\equiv\epsilon\pmod 2}\binom{n}{j}^2}
  {\max_{j\equiv\epsilon\pmod 2}\binom{n}{j}}\right\rceil
  \;\ge\; \frac{2^{n-1}}{\sqrt{2}}
  \qquad (n\ge 2).
\]
At \(n=3\), odd layers give \(\sum_{j\text{ odd}}\binom{3}{j}^2 = 3^2+1^2=10\)
divided by \(\max=3\), so \(\chow_K(P_3)\ge\lceil 10/3\rceil=4\) (matching the
exact rank over \(\CC\) first established by Ilten and
Teitler~\cite{IltenTeitler}). At \(n=4\), odd layers give
\(\lceil(4^2+4^2)/4\rceil=8\), closing \(\chow_K(P_4)=8\) directly. At \(n=6\),
\(D_6=31\), and a short direct order-six analysis in~\cite{CompanionAllN}
closes \(\chow_K(P_6)=32\).
\end{example}

Example~\ref{ex:n3-quadric} captures the unifying moral of the series:
\emph{single-layer rank tests see only \(\binom{n}{\lfloor n/2\rfloor}\);
coupling multiple layers simultaneously breaks the \(\sqrt{n}\) barrier.}
The remaining challenge is to climb from \(G_n/\sqrt{2}\approx 0.707\,G_n\)
to \(G_n=2^{n-1}\)---and to understand why standard algebraic-geometry and
complexity shortcuts stall along the way.

\section{Why Standard Shortcuts Fail: The Barrier Landscape}

Two companion manuscripts (\cite{CompanionLocal} and \cite{CompanionBarriers})
map out which lower-bound frameworks face transfer constraints or are
\emph{provably incapable} of reaching \(2^{n-1}\). These negative theorems
explain why the positive proofs in Sections~\ref{sec:border}--\ref{sec:largen}
must take their specific forms.

\subsection{Barrier 1: Closed-test transfer, band flattenings, and Young flattenings}

A natural geometric strategy is to replace the catalecticant \(C^{(j,n-j)}_F\)
by a linear \emph{flattening} \(M:S^n V\to \operatorname{Hom}_K(E_1,E_2)\)
whose rank on every single product \(F=\ell_1\cdots\ell_n\) is at most \(r_1\),
and hope that \(\rank M(P_n)/r_1\) reaches \(2^{n-1}\). Three theorems in
\cite{CompanionBarriers} delimit closed tests and standard flattening families:

\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Closed-test transfer (\cite[Theorem~1]{CompanionBarriers}).} Any
  certificate defined by Zariski-closed equations on \(S^n V\) is bounded above
  by \(\bchow_K(P_n)\), which obeys the upper chain
  \(\bchow_K(P_n)\le\br_K(T_n)\le\bwr(m_n)=2^{n-1}\) (using Han's border Waring
  equality for the monomial \(m_n=x_1\cdots x_n\)~\cite{HanMonomial}). This is
  a \emph{necessary transfer condition}, not an unconditional impossibility---as
  \(B_3=4\), \(B_4=8\), and \(B_5=16\) illustrate---showing that any closed
  certificate proving \(\chow_K(P_n)=2^{n-1}\) must simultaneously establish
  border tensor rank \(\br_K(T_n)=2^{n-1}\).
  \item \emph{Coupled band flattenings with bandwidth \(a\le n-3\).}
  Consider coupling partial derivatives across a band of layers of width~\(a\)
  using arbitrary homogeneous polynomial coupling symbols of degree
  \(n-k-l\le a\) (the free-endpoint band model of
  \cite[Theorem~3]{CompanionBarriers}). Even optimizing over all shift maps,
  the rank-quotient ceiling \(U(n,a)\) stays strictly below \(2^{n-1}\)
  whenever \(a\le n-3\); fixed-width coupling (\(a=1,2,\dots\)) never closes
  the gap as \(n\) grows.
  \item \emph{Common-twist Young flattenings.}
  Koszul--Young flattenings~\cite{LandsbergOttaviani} are a central tool in
  border tensor rank. In~\cite[Theorem~4]{CompanionBarriers}, Weyl dimension
  ratios together with Schur--Weyl projection and row-shear character
  orthogonality show that for \(n\ge 128\), any common-twist Young flattening
  whose auxiliary representation satisfies the box budget
  \(h_{\mathrm{box}}\le n^2/1024\) has rank quotient at most
  \(2^{n-1}-2^{n/10}\).
\end{enumerate}

\subsection{Barrier 2: Polynomial certificates need exponential support}

What if we allow \emph{nonlinear} polynomial certificates---a polynomial map
\(Q\) sending \(m\) summands' gradient data to a dual functional separating
\(P_n\) from \(m\)-term sums? Here \cite[Lemma~1 and Theorem~5]{CompanionBarriers}
establish an algebraic obstruction: for every \(n\ge 3\), \emph{no nonzero
homogeneous polynomial of degree \(1,2\), or \(3\) vanishes on the cone of
completely decomposable \(n\)-ics \(\mathrm{Ch}_1^0\subset S^n V\)}.
Consequently, any such polynomial gradient certificate refuting \(m\) summands
must have total degree \(\deg Q\ge 3m\) (more generally \(\ge bm\)) and
expanded multi-parent block support at least \(4^m\) (more generally
\((b+1)^m\) whenever degree-\(b\) faithfulness holds).

\subsection{Barrier 3: Signed cancellation defeats every local multiplier}

Moreover, \cite{CompanionLocal} establishes an obstruction against
\emph{arbitrary non-polynomial local tests}. Suppose one inspects a candidate
family of \(m\) products inside any nonempty Zariski open set
\(\mathcal{U}\) (for instance, \(m=2^{n-1}-1\) products in general position)
and allows each local multiplier \(Q_\lambda\) (with zero constant term
\(Q_\lambda(y_{S_\lambda},0)=0\)) to be linear in the residual while depending
arbitrarily (even non-polynomially) on up to \(m-1\) summands, or more
generally to be polynomial in the residual of degree~\(d_\lambda\) obeying the
cost budget \(|S_\lambda|+d_\lambda\le m\) (combining the number of inspected
summands \(|S_\lambda|\) and the residual degree \(d_\lambda\)).

The four-way equivalence of~\cite[Theorem~1]{CompanionLocal} proves that no
such local refutation can succeed whenever \(P_n/m\) lies in the affine hull
of the single-product locus (for \(\perm_n\) and every \(1\le m<2^{n-1}\),
this holds even on a matching-normalized single-seed torus family whose exact
rank is \(2^{n-1}\)~\cite[Corollary~1 and Theorem~2]{CompanionLocal}): on every
nonempty Zariski open set \(\mathcal{U}\), there exists a finite \(K\)-valued
signed measure of total mass~\(1\), supported entirely on wrong \(m\)-tuples in
\(\mathcal{U}\), whose weighted residual vanishes on every \((m-1)\)-summand
fiber.

\begin{example}[Signed cancellation on a two-summand grid~{\cite[Example~2]{CompanionLocal}}]
Take scalar summands over \(\QQ\) with target \(P=0\), drawing the first
summand from \(\{1,2\}\) and the second from \(\{3,4\}\). Entrywise
multiplication of the residual matrix \(R\) by the signed weight matrix
\(\mu\) produces an alternating checkerboard:
\[
  R = \begin{pmatrix}4 & 5\\ 5 & 6\end{pmatrix},\qquad
  \mu = \begin{pmatrix}15 & -12\\ -12 & 10\end{pmatrix},\qquad
  \mu\circ R = 60\begin{pmatrix}1 & -1\\ -1 & 1\end{pmatrix}.
\]
The entries of \(\mu\) sum to \(15-12-12+10=1\), while every row and every
column of \(\mu\circ R\) sums to \(0\); hence any arbitrary function of the
first summand alone or the second summand alone is annihilated simultaneously.
In~\cite{CompanionLocal}, truncated Boolean Koszul exactness transports this
cancellation to vector-valued residuals on arbitrary nonempty Zariski open
sets.
\end{example}

Finally, \cite[Theorems~6--7]{CompanionBarriers} examine whether non-closed
true-quotient arguments can be salvaged via saturated flat limits along
one-parameter curves \(t\to 0\): explicit families (Curve~A for \(n\ge 3\),
which violates submodularity for all \(n\ge 4\) and violates cross-degree
multiplication and central reverse orthogonality for all \(n\ge 5\); and
Curve~B for \(n\ge 4\)) show that saturated increments break these true-quotient
laws and drive the whole-table central capacity slack strictly
negative while still specializing to \(P_n\) at \(t=0\).

\paragraph{Takeaway from the barriers.}
Together, these negative results rule out fixed-width flattenings and
cost-bounded local tests and motivate the proof mechanisms adopted in the
remaining papers:
\begin{itemize}
  \item For \emph{border rank} in small orders (\(n=4,5\)), linear
  catalecticants are replaced by \emph{nonlinear projections} (Grassmannian
  quotients or saturated local algebras along a valuation arc) that eliminate
  or couple multiple summands simultaneously.
  \item For \emph{exact Chow rank} in general \(n\), fixed-width flattenings
  and local multipliers are replaced by a \emph{whole-table multi-layer
  differential budget} across an \(\Omega(\sqrt{n})\) window, coupling all
  summands globally on a single joint differential image.
\end{itemize}

\section{Exact Border Ranks at Orders \texorpdfstring{\(3, 4,\)}{3, 4,} and \texorpdfstring{\(5\)}{5}}\label{sec:border}

Recall from~\eqref{eq:hierarchy} that proving \(\bchow_K(P_n)=2^{n-1}\)
simultaneously closes \emph{all four} exact and border invariants at order~\(n\):
\[
  \bchow_K(P_n) = \chow_K(P_n) = \br_K(T_n) = R_K(T_n) = 2^{n-1}.
\]

\subsection{Orders \texorpdfstring{\(3\) and \(4\)}{3 and 4}: bilateral Grassmannian projection in one page}

Order four~\cite[Section~2]{CompanionBorder} admits a short, completely
computer-free proof (upgrading the tensor border bound \(\br_K(T_4)=8\) of Han,
Ju, and Kim~\cite{HanJuKim} to unrestricted border Chow rank and recovering the
order-three border rank \(B_3=4\) of Ilten and Teitler~\cite{IltenTeitler} over
arbitrary characteristic-zero fields) that has also been verified
unconditionally end to end in Lean~4. Its entire argument fits in one concrete
example.

\begin{example}[Complete sketch of \(\bchow_K(P_4)=8\) and \(\bchow_K(P_3)=4\)]\label{ex:p4}
Consider the middle catalecticant matrix \(C^{(2,2)}_{P_4}\), mapping
degree-\(2\) differential operators \(S_2\) to degree-\(2\) polynomials
\(S^2 V\). By~\eqref{eq:perm-dim}, \(C^{(2,2)}_{P_4}\) has rank
\(\binom{4}{2}^2 = 36\), while any single product \(F=\ell_1\ell_2\ell_3\ell_4\)
has \(\rank C^{(2,2)}_F \le \binom{4}{2}=6\). Naive subadditivity gives only
\(36/6 = 6\), leaving a gap of two below \(8\).

Suppose first that \(F = \sum_{i=1}^7 F_i\) is an exact sum of \(7\) products.
Pick the \emph{first two} summands \(F_1 = \ell_{1,1}\cdots\ell_{1,4}\) and
\(F_2 = \ell_{2,1}\cdots\ell_{2,4}\):
\begin{itemize}
  \item All degree-\(2\) partial derivatives of \(F_1\) lie in \(S^2 U_1\),
  where \(U_1 := \Span\{\ell_{1,1},\dots,\ell_{1,4}\}\) has dimension at most
  \(4\) (enlarge \(U_1\) to a \(4\)-plane \(A\subset V\)).
  \item Similarly, every degree-\(2\) differential operator vanishing on
  \(S^2 B\) (for a \(4\)-plane \(B\subset V\) containing the factors of
  \(F_2\)) annihilates \(F_2\in S^4 B\).
\end{itemize}
Project \(C^{(2,2)}_F\) \emph{bilaterally}: quotient the codomain \(S^2 V\) by
\(S^2 A\) (killing \(F_1\)) and restrict the domain \(S_2\) to operators
annihilating \(S^2 B\) (equivalently, quotient the dual side by \(S^2 B\),
killing \(F_2\)). What remains is the projected map
\[
  \widetilde{C}(F; A, B) := \pi_A \circ C^{(2,2)}_F \circ \pi_B^{\mathsf{t}}.
\]
Because \(F_1\) and \(F_2\) are eliminated, only the \(5\) remaining summands
\(F_3,\dots,F_7\) contribute, giving
\[
  \rank \widetilde{C}(F; A, B) \;\le\; 5\cdot 6 = 30.
\]
The key geometric step (\cite[Lemma~2]{CompanionBorder}) is that the locus
\[
  \bigl\{F\in S^4 V_{\KK} : \exists\,(A,B)\in \mathrm{Gr}(4,V_{\KK})\times\mathrm{Gr}(4,V_{\KK})
  \text{ with } \rank \widetilde{C}(F; A, B) \le 30\bigr\}
\]
is \emph{Zariski-closed}, because \(\mathrm{Gr}(4,V_{\KK})\times\mathrm{Gr}(4,V_{\KK})\) is
projective (hence proper) and the rank condition \(\le 30\) is closed on the
incidence variety. Therefore, if \(P_4\in\Sigma_7\) in the \emph{border} sense,
there still exists a pair of \(4\)-planes \(A, B \subset V_{\KK}\) with
\(\rank \widetilde{C}(P_4; A, B) \le 30\).

However, an elementary check (\cite[Lemma~1]{CompanionBorder}) proves that for
\emph{any} \(4\)-plane \(A\subset V_{\KK}\), the space \(S^2 A\) meets the
\(36\)-dimensional span of \(2\times 2\) subpermanents \(W_2=\Op_2(P_4)\) in
dimension \emph{at most \(1\)}: every nonzero quadric in \(W_2\) has rank at
least \(4\), whereas any two-dimensional pencil of quadrics in \(S^2 A\)
(\(\dim A=4\)) contains a singular quadric of rank at most \(3\) over \(\KK\)
(the determinant of a \(4\times 4\) symmetric pencil is a homogeneous
degree-\(4\) polynomial in two variables and therefore has a nontrivial root).
Quotienting by \(S^2 A\) on the left and \(S^2 B\) on the right therefore drops
the rank of \(C^{(2,2)}_{P_4}\) by at most \(1+1=2\):
\[
  \rank \widetilde{C}(P_4; A, B) \;\ge\; 36 - 1 - 1 = 34 \;>\; 30.
\]
This contradiction proves \(P_4\notin\Sigma_7\), hence \(\bchow_K(P_4)=8\).
(For \(n=3\), a single unilateral projection of \(C^{(1,2)}_{P_3}:S_1\to S^2 V\)
modulo \(S^2 B\) for one \(3\)-plane \(B\subset V_{\KK}\) leaves
\(\rank \le 2\cdot 3 = 6\) against \(9 - 0 = 9\), because every nonzero quadric
in \(\Op_1(P_3)\) has rank at least \(4\) and therefore cannot lie in
\(S^2 B\), recovering \(\bchow_K(P_3)=4\) over arbitrary characteristic-zero
fields~\cite{IltenTeitler}.)
\end{example}

\subsection{Order \texorpdfstring{\(5\)}{5}: why bilateral projection breaks and how local Artinian algebras close \texorpdfstring{\(B_5=16\)}{B\_5=16}}

Trying Example~\ref{ex:p4} at \(n=5\) immediately stalls:
\(\dim\Op_2(P_5)=\binom{5}{2}^2 = 100\), each summand has rank at most
\(\binom{5}{2}=10\), and at \(m=15\) killing two summands still leaves
\(13\cdot 10 = 130 > 100\). Upgrading the exact tensor rank
\(R_K(T_5)=16\) of Han and Song~\cite{HanSong} and the border interval
\(\br_K(T_5)\in\{15,16\}\) of Han, Ju, and Kim~\cite{HanJuKim} to
\(B_5 = \br_K(T_5) = 16\) in~\cite[Sections~3--4]{CompanionBorder} therefore
tracks all \(15\)
summands simultaneously along a single degenerating curve (see
Section~\ref{sec:glossary} for brief definitions of the algebraic terms below).

\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Valuation arc and pole-immune complementary annihilation.}
  Assuming \(P_5\in\Sigma_{15}\), pass to a single discrete valuation arc
  \(F_1(t),\dots,F_{15}(t)\) whose sum \(\sum_{i=1}^{15} F_i(t)\) approaches
  \(P_5\) (allowing unbounded canceling
  poles) and apply row/column torus specialization so that every saturated
  batch derivative space \(E_d(I)\) (\(d=2,3\), \(I\subseteq\{1,\dots,15\}\))
  is torus-invariant while obeying the exact complementary annihilation bound
  \(c_3(I) + c_2(J) \ge 100\) for every partition \(I\sqcup J=\{1,\dots,15\}\),
  where \(c_d(I):=\dim(E_d(I)\cap W_d)\) counts captured \(d\times d\)
  subpermanents.

  \item \emph{Double-axis shadow and ten-cell sieve.} A finite exact-integer
  shadow minimization (\(b(32)=59\), \(b(49)=78\)) forces every pair of
  summands \(\{i,i'\}\) to hit at least \(8\) distinct \(2\times 2\)
  subpermanents inside their joint \(10\)-cell support \(T_{i,i'}\).
  Exhaustive exact-integer enumeration over all \(\binom{25}{10}=3{,}268{,}760\)
  ten-cell subsets (\(3{,}420\) with \(\ge 8\) rectangles in \(4\) symmetry
  orbits; \(31{,}626\) distinct-plane pairs per representative) rules out every
  distinct-plane pair: all pairs share the exact same limit \(5\)-plane
  \(U_i = U_{i'}\), equal either to a full row/column or to a \(3\times 3\)
  cross.

  \item \emph{Common-axis collapse.} The leading graph difference
  \(X_i(t)-X_{i'}(t)=t^a X(t)\) satisfies a linear symmetry system
  \(M X^{\mathsf{t}}=X M^{\mathsf{t}}\) in \(100\) unknowns. On a
  \(3\times 3\) cross this system has exact rank \(100\) (forcing \(X=0\),
  contradiction), whereas on a full row each of the \(56\) edge subsets of
  size \(\ge 8\) has exact rank \(99\), forcing all \(15\) summands onto one
  common row and forcing every nonempty batch \(I\) to lose at least \(10\)
  quadratic dimensions (\(l_2(I)\ge 10\)).

  \item \emph{Local Artinian plane algebra trap.} Once all \(15\) summands
  collapse onto one row \(U\), their graph subalgebra modulo \(t\) forms a
  local Artinian algebra \(A_I\) whose Hilbert function bounds \(c_3(I)\) from
  above; on a pinched \(10\)-batch \(J\) inside a \((5,10)\) partition
  \(I\sqcup J\), a downward-closed square-free exponent set
  \(\DD_J\subseteq\{0,1\}^4\) yields \(c_3(J)\le 50\),
  while complementary annihilation gives \(c_3(J)\ge 100 - c_2(I)\ge 100-40=60\).
  The clash \(60\le c_3(J)\le 50\) proves \(B_5=16\).
\end{enumerate}

\section{Breaking the Wall for All \texorpdfstring{\(n\)}{n}: Explicit Tower-Free Bounds}

We now turn to \emph{ordinary exact Chow rank} \(\chow_K(P_n)\) for arbitrary
\(n\ge 2\). While Example~\ref{ex:n3-quadric} reaches
\(2^{n-1}/\sqrt{2}\approx 0.707\,G_n\), closing the remaining gap to
\(1 - O(n^{-1/2})\) without exponential tower thresholds is the subject
of~\cite{CompanionAllN}.

\begin{theorem}[Explicit all-order lower bounds~{\cite[Theorems~1--2]{CompanionAllN}}]\label{thm:alln-overview}
Let \(K\) be any field of characteristic zero and recall \(G_n=2^{n-1}\). Then
for arbitrary unrestricted decompositions~\eqref{eq:chow}:
\begin{align*}
  \frac{\chow_K(P_n)}{G_n} &> 1 - \frac{7.68}{\sqrt{n}}
  &&\text{for all } n\ge 2,\\
  \frac{\chow_K(P_n)}{G_n} &> 0.75019 > \frac{3}{4}
  &&\text{for all } n\ge 200.
\end{align*}
In particular, \(\chow_K(P_n)/2^{n-1}\to 1\) at an explicit \(O(n^{-1/2})\)
rate without exponential tower thresholds.
\end{theorem}

\subsection{The core idea: a weighted two-arm differential budget}

Why did the common quadric in Example~\ref{ex:n3-quadric} stall at
\(1/\sqrt{2}\)? Because it weighted every layer \(j\) of a fixed parity
equally, so a single summand's ceiling was set by the central peak
\(\binom{n}{\lfloor n/2\rfloor}\), whereas the squared binomial profile
\(\binom{n}{j}^2\) is \emph{narrower} than \(\binom{n}{j}\) by a factor of
\(\sqrt{2}\), giving
\(\frac{1}{2}\binom{2n}{n}/\binom{n}{\lfloor n/2\rfloor}\sim G_n/\sqrt{2}\);
normalizing layer~\(j\) by \(C_j:=\binom{n}{j}\) restores the full width of
\(\sum_j C_j = 2^n\).

To beat \(1/\sqrt{2}\), \cite{CompanionAllN} replaces uniform weights by a
bell-shaped nonnegative weight vector \(w_j\) across the Gaussian window
\(|j - n/2| = O(\sqrt{n})\) and charges each summand a small \emph{arrow toll}
along step-two arrows \(j \to j+2\) on both arms away from the middle.

\begin{example}[How a normalized weighted arrow works at \(n=4\)]
Write \(C_j:=\binom{n}{j}\), \(X_{ij}:=\rho_i(S_j)\subseteq (E_i)_j\),
\(V_{ij}\subseteq X_{ij}\) for the incremental subspace of parent~\(i\) after
eliminating predecessors \(1,\dots,i-1\),
\(V'_{ij}\subseteq V_{ij}\) for its annihilator sub-increment
(\(\rho_i(f)\) with \(f\in\Ann(P_n)_j\)), and
\(Y_i:=\rho_i(\Ann(P_n)_2)\subseteq (E_i)_2\).
In~\cite[Proposition~1]{CompanionAllN}, symmetric weights
\(0\le w_j=w_{n-j}\le 1\) with \(w_s=w_{s+1}=1\) (\(s:=\lfloor n/2\rfloor\))
are applied to the \emph{normalized} layer deficits across all parents
(\(\sum_{i=1}^m (\dim V_{ij}-\dim V'_{ij})/C_j = C_j\)): for each middle
parity \(e\in\{s,s+1\}\), telescoping the two upward arms ending at \(a=e\)
and \(a=n-e\), reflecting the second arm's permanent layers via
\(w_{n-j}C_{n-j}=w_j C_j\), and averaging over \(e\in\{s,s+1\}\) (a factor of
\(\frac{1}{2}\)) yields the global budget
\[
  G_n\mathcal{M}(w)
  = \frac{1}{2}\sum_{j=0}^n C_j w_j
  \;\le\; \sum_{i=1}^m\left(\mathcal{P}_i^{\mathrm{end}}
  + \sum_{0\le j<s} E_{ij}^{\mathrm{pay}}\right),
\]
where \(\mathcal{P}_i^{\mathrm{end}}:=\frac{1}{2}(\mathcal{P}_{i,s}^{\mathrm{end}}+\mathcal{P}_{i,s+1}^{\mathrm{end}})\le 1\)
averages the two parity endpoint prices and each upward arrow \(j\to j+2\)
(\(0\le j<s\), occurring in at most two of the four arms before the
\(\frac{1}{2}\) average) carries toll
\(E_{ij}^{\mathrm{pay}}=(w_j\dim V_{ij}/C_j - w_{j+2}\dim(Y_i V_{ij})/C_{j+2})_+\).
(Reflecting the permanent layers on the left-hand side via
\(w_{n-j}C_{n-j}=w_j C_j\) keeps all arrow tolls on the upward lower half
\(0\le j<s\).)
At \(n=4\) (\(s=2\), \(w_1=w_2=w_3=1\), \(w_0=w_4\in[0,1]\)), the \(e=2\)
parity uses two copies of the \(0\to 2\) arm and the \(e=3\) parity uses one
copy of \(1\to 3\) (giving per-parent cost
\(\mathcal{P}_i^{\mathrm{end}}+E_{i0}^{\mathrm{pay}}+\frac{1}{2}E_{i1}^{\mathrm{pay}}\));
the straddling arrow \(1\to 3\) has binomial ratio \(b_1=C_1/C_3=1=w_1/w_3\)
and is automatically free (\(E_{i1}^{\mathrm{pay}}=0\)), while the weighted
numerator equals \(G_4\mathcal{M}(w)=\frac{1}{2}(w_0+4+6+4+w_0)=7+w_0\).
Setting \(w_0=w_4=b_0:=C_0/C_2=1/6\) makes \(0\to 2\) (and symmetrically the
reflected \(4\to 2\) layer) free as well
(\(E_{i0}^{\mathrm{pay}}\le(w_0-b_0 w_2)_+\dim V_{i0}/C_0=0\)), already
yielding \(m\ge 7+1/6\) and hence \(\chow_K(P_4)=8\). Raising \(w_0\) above
\(1/6\) toward \(1\) pushes the numerator \(7+w_0\) toward \(8=G_4\), while a
full-growth parent still pays zero arrow toll. At large \(n\), choosing
\(w_j/w_{j+2}>b_j\) across the Gaussian window \(|j-n/2|=O(\sqrt{n})\) lifts
the certified ratio from \(1/\sqrt{2}\) up to \(1-O(n^{-1/2})\).
\end{example}

\subsection{Why high-capacity parents cannot evade the arrow toll}

Embedding the finitely generated subfield of coefficients into \(\CC\) allows
Hermitian inner products while preserving all dimensions over~\(K\). Each
parent \(i\) now falls into one of two regimes across the Gaussian window.

\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Low-capacity parents} (\(\dim X_{ij}/C_j \le \gamma\) throughout
  the window, with \(\gamma\approx 0.12\)--\(0.14\) at large \(n\)): their
  subproduct dimension is so small on every window layer that either naive
  injection or (in the infinite tail when outer-window capacity is nonnegligible)
  Pinsker-type entropy rebalancing keeps their total weighted cost well below
  \(1\).

  \item \emph{High-capacity parents} (\(\dim X_{ij}/C_j > \gamma\) on some
  window layer): four analytical steps bound their arrow defect in
  \cite{CompanionAllN} (see Section~\ref{sec:glossary} for term summaries):
  \begin{itemize}
    \item \emph{Greedy-basis matroid marginal:} High subproduct dimension forces
    every large subset of the \(n\) factors \(\ell_{i1},\dots,\ell_{in}\) to
    have high linear rank, summarized by a concave defect profile
    \(D(a)=a-2f(a)\).

    \item \emph{Threshold-graph network flow and Cauchy--Binet balancing:}
    For any real vertex weights \(w\in\RR^T\) on an independent \(k\)-subset
    \(T\) of factors, pivot-rectangle capacities on the threshold graphs
    \(B_t=\{\{u,v\}\subset T : w_u+w_v\ge t\}\) feed a bipartite
    max-flow/min-cut argument; Cauchy--Binet slot rescaling then balances the
    orthogonal projection \(P\) onto a \(d\)-dimensional subspace
    \(Y_0\subseteq Y_i\) near the matroid marginal \((2d/k)\pi\) with
    compressed \(\ell_2\)-variance.

    \item \emph{Safe fourth-moment truncation and Jacobi extremality:} To turn
    low-order moments (\(\mathbb{E} Z^2\), \(\mathbb{E} Z^3\), and
    \(\mathbb{E} Z^4\)) of the centered one-swap operator \(Z\) on layer~\(j\)
    into a rigorous lower bound on the matrix rank and trace of the step-two
    map without false sign cancellation, \cite{CompanionAllN} establishes an
    exact Jacobi-matrix extremal bound over all real Borel probability laws,
    attained by three-atom and rigid two-atom measures.

    \item \emph{Swap harmonics and coherence:} Decomposing the swap commutator
    into orthogonal Johnson-scheme harmonics separates the coherent one-swap
    variance (parameterized by \(\zeta\in[0,1]\)) from the incoherent part.
    Maximizing the accumulated tolls over a single fixed \(\zeta\) across both
    arms bounds every high-capacity parent's cost strictly below the budget
    needed for Theorem~\ref{thm:alln-overview}.
  \end{itemize}
\end{enumerate}

The analytical inequalities cover the entire infinite tail \(n\ge 32{,}768\).
The finite high range \(1025\le n\le 32{,}767\) for Theorem~1 of~\cite{CompanionAllN},
the five finite segments covering \(200\le n\le 1024\) for Theorem~2
of~\cite{CompanionAllN}, the low-order bridge \(2\le n\le 1024\) completing
Theorem~1 for all \(n\ge 2\) (combining \(D_n\) with Segments~1--2), and the
infinite-tail grid constants are verified by a standalone exact-rational Python
script using zero floating-point arithmetic.

\section{Exact Equality and Rigidity in Large Orders}\label{sec:largen}

Theorem~\ref{thm:alln-overview} proves \(\chow_K(P_n)=(1-O(n^{-1/2}))\,2^{n-1}\)
for every \(n\ge 2\), leaving open whether an ingenious decomposition could
save \(O(2^{n-1}/\sqrt{n})\) summands. The large-order
monograph~\cite{CompanionLargeN} resolves this for all sufficiently large
\(n\), establishing exact rank \(2^{n-1}\), minimal-length uniqueness, and
rigidity of \emph{first-derivative covers}.

\begin{theorem}[Large-\(n\) exactness, uniqueness, and cover rigidity~{\cite[Theorems~1--3]{CompanionLargeN}}]\label{thm:largen-overview}
There exists an absolute threshold \(N_M\) (independent of the field) such that
for every field \(K\) of characteristic zero and every \(n\ge N_M\):
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Exact Chow rank:} \(\chow_K(P_n) = 2^{n-1}\) for arbitrary
  unrestricted decompositions~\eqref{eq:chow}.
  \item \emph{Minimal-length uniqueness:} Every decomposition of \(P_n\) into
  \(2^{n-1}\) products of linear forms equals Glynn's formula~\eqref{eq:glynn}
  up to row rescaling, matrix transposition, and individual nonzero scalar
  multiples of each product's factors, with uniquely determined normalized
  coefficients.
  \item \emph{First-derivative cover rigidity:} Suppose \(m\) products
  \(F_1,\dots,F_m\) of \(n\) linear forms satisfy the unweighted subspace
  inclusion
  \begin{equation}\label{eq:cover}
    \Op_1(P_n) \;\subseteq\; \sum_{i=1}^m \Op_1(F_i).
  \end{equation}
  Then already \(m\ge 2^{n-1}\); moreover, when \(m=2^{n-1}\), all \(2^{n-1}\)
  products are nonzero, follow the same complete bijective sign-form
  classification as Glynn's formula, and have tangent and diagonal-action
  summation kernels both of dimension exactly \(n-1\).
\end{enumerate}
\end{theorem}

\begin{remark}[Formal verification scope]
All three qualitative statements of Theorem~\ref{thm:largen-overview} (above an
existential field-uniform threshold) are formally verified end to end in
Lean~4 across a \(760\)-module archive (\(660\) frozen core modules plus a
\(100\)-module supplement covering both cover-first and independent
scalar-first proof orders as well as the order-\(4\) second-derivative cover
minimum~\(7\), totaling \(17{,}094\) replayed declarations); explicit numerical
bounds on \(N_M\) and English exposition lie outside the Lean formalization.
\end{remark}

\subsection{Why first-derivative covers? Overview of the four-stage proof}

Condition~\eqref{eq:cover} discards the scalar weights \(c_i\) altogether and
asks only that the \(n^2\)-dimensional span of the \((n-1)\times(n-1)\)
subpermanents sit inside the sum of the first-derivative spaces of \(m\)
products. Dropping the weights turns the hypothesis into a pure linear subspace inclusion
that passes cleanly to quotients and linear projections of the derivative space,
eliminating hidden scalar cancellations. The proof
in~\cite{CompanionLargeN} is organized into two parts---Part~I (Sections~2--13,
Stages~1--3 below) and Part~II (Sections~14--16, Stage~4 below; Section~17
summarizes the Lean~4 formalization and supplement).

\begin{enumerate}[label=\textup{\textbf{Stage~\arabic*:}}]
  \item \emph{Reading slots adaptively and separating dependence
  (\cite[Sections~2--6]{CompanionLargeN}).}
  For each product \(F_i = \ell_{i,1}\cdots\ell_{i,n}\), keeping the \(n\)
  slot positions distinct inside the square-free algebra \(\BB_i\) yields two
  dual quotient presentations \(Q_j^{\mathrm{in}}\simeq Q_j^{\mathrm{out}}\)
  whose average cancels kernel losses cleanly across degrees. Hypergeometric
  random sampling detects linear dependence, and balanced multipliers yield a
  relative Schatten trace estimate on a fixed middle layer.

  \item \emph{Extremal shortfall, influential coordinates, and adaptive flag
  trees (\cite[Sections~7--9]{CompanionLargeN}).}
  Writing \(J_i:=\phi_i(\Ann(P_n)_2)\subseteq\BB_{i,2}\) (in the notation of
  \cite{CompanionLargeN}) for the quadratic annihilator image of summand~\(i\),
  when \(J_i\) is a proper subspace (for example, at \(n=4\), the four linearly
  independent factors \(\ell_1=x_{11}+x_{12}\), \(\ell_2=x_{22}+x_{21}\),
  \(\ell_3=x_{11}-x_{12}\), and \(\ell_4=x_{22}-x_{21}\) satisfy
  \(\frac{1}{2}(\ell_1\ell_2+\ell_3\ell_4)=x_{11}x_{22}+x_{12}x_{21}\in\Op_2(P_4)\),
  cutting \(J_i\) to dimension \(5<6\)), under the small-growth and
  low-entry-loss contradiction hypotheses of~\cite{CompanionLargeN}, choosing a
  subspace of maximal shortfall forces positive density and a Johnson-scheme
  influential coordinate slot; querying slots adaptively along a flag tree
  extracts a strict local growth gain.

  \item \emph{Complementary middle pairing and exact count \(m\ge 2^{n-1}\)
  (\cite[Sections~10--13]{CompanionLargeN}).}
  Sorting summands into five classes and applying cubic and quintic witnesses
  on a single subboard turns any non-sign-form deviation into a strict tail
  loss in the complementary pairing across the middle layers, proving
  \(m\ge 2^{n-1}\) for all \(n\ge N_M\).

  \item \emph{Shared rigidity core and sign-form reconstruction
  (\cite[Sections~14--16]{CompanionLargeN}).}
  At \(m=2^{n-1}\), every surviving summand has independent factors and full
  quadratic image \(J_i=\BB_{i,2}\), all summands share a common quadratic
  kernel on \(\Ann(P_n)_2\), and the family spans the full linear space
  \(Z_1=V\). A common rigidity argument
  then locks all \(2^{n-1}\) products into a complete bijection with Glynn's
  sign patterns (up to row scaling and transposition), yielding both
  Theorem~\ref{thm:largen-overview}(2) (with coefficients) and
  Theorem~\ref{thm:largen-overview}(3) (independently, from~\eqref{eq:cover}
  alone, with double-kernel dimensions \(\Delta=\delta=n-1\)).
\end{enumerate}

\section{Why the Determinant Exceeds \texorpdfstring{\(2^{n-1}\)}{2 to the n-1}, and Why the Permanent Escapes}\label{sec:det}

The shallow complexity reversal between \(\det_n\) and \(\perm_n\) becomes
completely explicit in~\cite{CompanionDet}, which establishes an elementary
all-order separation \(\chow_K(\det_n)>2^{n-1}\) for every \(n\ge 3\) and uses
a dual Clifford lift to pinpoint the algebraic mechanism that lets \(\perm_n\)
stay at \(2^{n-1}\).

\begin{theorem}[Determinant separation, \(\det_4\), \(\perm_{A_4}\), and dual Clifford ceiling~{\cite[Theorems~1--5]{CompanionDet}}]\label{thm:det-overview}
Let \(K\) be any field of characteristic zero.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{All-order unconditional separation:} For every \(n\ge 2\),
  \[
    \chow_K(\det_n)
    \;\ge\; \left\lceil\frac{\binom{2n}{n}-\binom{2n-2}{n-1}}{\binom{n}{\lfloor n/2\rfloor}}\right\rceil,
  \]
  which strictly exceeds \(2^{n-1}\) for every \(n\ge 3\) and approaches
  \(\frac{3}{2\sqrt{2}}\cdot 2^{n-1}\approx 1.06066\cdot 2^{n-1}\).
  \item \emph{Rank-one dominant and multilinear tensor decompositions:} Passing
  to a graded true-quotient filtration and averaging Boolean sign flips over
  \(\{\pm 1\}^n\) shows that any rank-one dominant Chow decomposition of
  length~\(m\)---and in particular any multilinear tensor decomposition, giving
  \(R_K(\det_n)\ge\lceil\Phi^*(n)\rceil\)---satisfies
  \(m\ge\lceil\Phi^*(n)\rceil\sim\frac{3}{2}\cdot 2^{n-1}\), where
  \(\Phi^*(n):=2^n-\sum_{j=0}^{n-1}\binom{n-1}{j}^2/\min\bigl(\binom{n}{j},\binom{n}{j+1}\bigr)\).

  \item \emph{Order \(n=4\):} Combining a Segre classification of non-dominant
  subspaces in \(\KK^{4\times 4}\), zero defect for height \(\le 3\), a
  universal \(\frac{1}{12}\) defect cap on \(U_2\otimes V_2\) blocks, and the
  equivariant projection \(\Sym^2\twoheadrightarrow\Lambda^2\otimes\Lambda^2\)
  on the same decomposition yields \(10\le\chow_K(\det_4)\le 12\) (with the
  upper bound \(12\) from~\cite{JuKimKim,KimJuKim}).

  \item \emph{Mixed forms and \(\perm_{A_4}\):} The same telescope bounds
  \(\chow_K(\perm_n+\lambda\det_n)\) (\(\lambda\in K^\times\), \(n\ge 4\)),
  while at \(n=4\) the middle catalecticant (rank \(72\) divided by \(6\))
  locks all four product and tensor ranks
  \(\bchow_K,\chow_K,\br_K,R_K\) of the alternating-group permanent
  \(\perm_{A_4}=\frac{1}{2}(\perm_4+\det_4)\) at~\(12\).

  \item \emph{Why \(\perm_n\) escapes:} Lifting a rank-one differential
  operator to the noncommutative biaxial Clifford operator
  \(D_{\alpha,\beta}=\sum_{r,c}\alpha_r\beta_c(\Gamma_r\Delta_c)\otimes\partial_{rc}\)
  over the rational function field \(\mathbb{K}:=K(\sqrt{-1})(\alpha,\beta)\)
  acting on the \(b\)-dimensional spinor space \(\mathbb{K}^b\)
  (\(b=2^{2\lfloor n/2\rfloor}\)) restores exterior rank
  \(b\binom{n-1}{j}^2\) in degree~\(j\) on \(A(\perm_n)\otimes\mathbb{K}^b\), satisfies the
  universal normalized kernel cap
  \(\kappa_D(F_i):=\frac{1}{b}\dim_{\mathbb{K}}\ker(D_{\alpha,\beta}|_{B(F_i)\otimes\mathbb{K}^b})\le 2^{n-1}\)
  (with exact row-pure law \(\kappa_D=2^{n-r}\binom{r}{\lfloor r/2\rfloor}\)
  allowing full inflation at column-span rank \(r=2\) even with empty
  anticommutation graph), and forces at least
  \(m_>(n)\sim\frac{3-2\sqrt{2}}{\sqrt{\pi n}}\,2^{n-1}\) inflated-kernel
  summands in any length-\(\le 2^{n-1}\) decomposition of \(\perm_n\).
\end{enumerate}
\end{theorem}

The contrast between Theorem~\ref{thm:det-overview} and
Section~\ref{sec:largen} is instructive: on \(\det_n\), a
single generic commutative rank-one operator \(L_{\alpha,\beta}=\sum\alpha_r\beta_c\partial_{rc}\)
acts on \(A(\det_n)\cong\bigoplus_j\Lambda^j K^n\otimes\Lambda^j K^n\) with
small rank \(\sum_j\binom{n-1}{j}^2=\binom{2n-2}{n-1}\) while keeping every
product's kernel dimension at most \(\binom{n}{\lfloor n/2\rfloor}\), breaking
\(2^{n-1}\) immediately; on \(\perm_n\), restoring the exterior signs requires
Clifford matrices whose noncommutativity inflates the single-summand kernel
ceiling from \(\binom{n}{\lfloor n/2\rfloor}\) all the way up to \(2^{n-1}\).

\section{Glossary of Recurring Mechanisms}\label{sec:glossary}

To keep Sections~\ref{sec:border}--\ref{sec:det} accessible without constant
back-referencing, we collect brief working definitions of the main specialized
notions appearing across the series.

\begin{description}[leftmargin=1.4em,style=nextline,itemsep=3pt]
  \item[\emph{Catalecticant matrix \(C^{(j,n-j)}_F\).}]
  The linear map \(S_j\to S^{n-j}V\) sending a degree-\(j\) differential
  operator \(D\) to \(D(F)\). Its rank equals \(\dim_K\Op_j(F)\), and
  bounded-rank loci are Zariski-closed.

  \item[\emph{Young flattening and box budget \(h_{\mathrm{box}}\).}]
  A \(\mathrm{GL}(V)\)-equivariant linear map \(S^n V\to\operatorname{Hom}_K(E_1,E_2)\)
  obtained by pairing partial derivatives with auxiliary Schur modules (as in
  Koszul--Young flattenings~\cite{LandsbergOttaviani}); for common-twist Young
  flattenings, the box budget \(h_{\mathrm{box}}\) records the auxiliary
  diagram-size parameter governing the rank-quotient ceiling.
  \item[\emph{Secant variety and border rank.}]
  The Zariski closure \(\Sigma_m=\overline{\Sigma_m^0}\) of all \(m\)-term
  sums of products of linear forms. A polynomial in \(\Sigma_m\) can be
  approximated by \(m\)-term sums whose individual summands may blow up (with
  canceling poles) while their sum converges.

  \item[\emph{Valuation arc and torus specialization.}]
  A one-parameter (or valuation-ring) family \(F_i(t)\) whose sum specializes
  to \(P_n\) at the residue point. Acting by diagonal row/column torus weights
  \(t^{u_r+v_c} x_{rc}\) forces limiting derivative spaces to break cleanly into
  monomial weight spaces without losing complementary annihilation bounds.
  \item[\emph{Local Artinian plane algebra \(A_I\).}]
  When a batch \(I\) of summands collapses to a single \(5\)-plane \(U\) at
  \(n=5\), the coordinate subalgebra generated by their graphs \(X_i(t):U\to Z\)
  modulo the uniformizer \(t\) forms a finite-dimensional commutative local
  algebra \(A_I\) whose nilpotent maximal ideal \(\mathfrak{m}_I\) bounds the
  cubic derivative hit count \(c_3(I)\).

  \item[\emph{Greedy-basis matroid marginal and defect profile \(D(a)\).}]
  Scanning the \(n\) linear factors of a product in order and keeping a greedy
  linear basis bounds the total subproduct dimension across all layers; a
  concave piecewise-linear defect profile \(D(a)=a-2f(a)\) records the excess
  of \(a\) over twice the minimum linear rank \(f(a)\) required on every
  \(a\)-element subset of factors.
  \item[\emph{Threshold-graph network flow and Cauchy--Binet balancing.}]
  Assigning pivot-rectangle capacities to edges of the vertex-weight threshold
  graphs \(B_t=\{\{u,v\}\subset T:w_u+w_v\ge t\}\), bipartite max-flow/min-cut
  and Cauchy--Binet slot rescaling balance the orthogonal projection \(P\) onto
  a subspace \(Y_0\subseteq Y_i\) near the matroid marginal \((2d/k)\pi\) with
  bounded \(\ell_2\)-variance.
  \item[\emph{Swap harmonics and coherence parameter \(\zeta\).}]
  Decomposing the swap commutator on \(j\)-subsets of \(\{1,\dots,n\}\) into
  orthogonal Johnson-scheme harmonics separates the coherent one-swap variance
  (recorded by \(\zeta\in[0,1]\)) from the incoherent part, coupling both arms
  of the weighted budget.

  \item[\emph{Tower-free explicit bound.}]
  A quantitative lower bound valid for every order \(n\) above a concrete small
  constant (or all \(n\ge 2\)) with explicit rational constants, avoiding
  existential or iterated-exponential (tower-type) thresholds.
  \item[\emph{First-derivative cover.}]
  The unweighted subspace inclusion \(\Op_1(P_n)\subseteq\sum_{i=1}^m\Op_1(F_i)\),
  which requires recovering every \((n-1)\times(n-1)\) subpermanent from the
  first derivatives of \(F_1,\dots,F_m\) without fixing scalar coefficients.
  \item[\emph{Rank-one operator telescope and biaxial Clifford lift.}]
  A generic rank-one differential operator \(L_{\alpha,\beta}=\sum\alpha_r\beta_c\partial_{rc}\)
  acts on \(A(\det_n)\) as \((\alpha\wedge\cdot)\otimes(\beta\wedge\cdot)\)
  with total rank \(\binom{2n-2}{n-1}\) while keeping every product's kernel
  dimension \(\le\binom{n}{\lfloor n/2\rfloor}\); its noncommutative tensor
  lift \(D_{\alpha,\beta}=\sum\alpha_r\beta_c(\Gamma_r\Delta_c)\otimes\partial_{rc}\)
  reproduces the exterior sign cancellations on \(A(\perm_n)\) at the cost of
  raising the per-product kernel ceiling from \(\binom{n}{\lfloor n/2\rfloor}\)
  to \(2^{n-1}\).
\end{description}

\section{Series Map, Verification Boundaries, and Open Frontier}

Table~\ref{tab:series-map} summarizes how all ten manuscripts in the research
program---the prior low-order monograph, the six core series papers, and the
three companion articles---fit together, alongside the exact proof and
verification boundary backing each manuscript.

\begin{table}[tbp]
\centering
\caption{Overview of the prior low-order study, the six-paper core series, and the three companion articles, with main theorems and verification boundaries. In Companions~A--C, \(\operatorname{dc}_K,\operatorname{sdc}_K,\operatorname{pfc}_K\) denote determinantal, symmetric determinantal, and Pfaffian complexity, \(F_{r,d}=\sum_{i=1}^r\prod_{j=1}^d x_{ij}\), \(P_n^{(q)}\) is the inversion-weighted \(q\)-permanent, ROABP denotes read-once oblivious algebraic branching programs, and \(c_n^{\mathrm{CLL}}:=(n!)^2/n^n\).}\label{tab:series-map}
\medskip
\scriptsize
{\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{22mm}>{\raggedright\arraybackslash}p{48mm}>{\raggedright\arraybackslash}p{14mm}>{\raggedright\arraybackslash}p{64mm}@{}}
\toprule
Manuscript & Headline Results & Length & Verification Boundary \\
\midrule
Prior~\cite{CompanionP310} & Exact \(\chow_K(P_n)=2^{n-1}\) for \(3\le n\le 10\) & \(127\) pp & Hexagon \texttt{2611.01338v2}; self-contained proofs for \(3\le n\le 10\) plus an exact-arithmetic Python verifier for parity ceilings, multiplicity profiles, Gale bounds, Ferrers shadows, and terminal margins. \\[3pt]
Paper~1~\cite{CompanionLargeN} & Exact \(\chow_K(P_n)=2^{n-1}\), uniqueness, and \(\Op_1\)-cover rigidity for \(n\ge N_M\) & \(84\)--\(85\) pp & Hexagon \texttt{2612.02828} (revised 23~Dec 2026); \textbf{Lean~4 end-to-end} (\(760\) modules: \(660\) frozen core + \(100\) supplement, \(17{,}094\) declarations) for all three qualitative main theorems, both proof orders, and \(n=4\) second-derivative cover minimum~\(7\); explicit \(N_M\) and prose lie outside Lean~4. \\[3pt]
Paper~2~\cite{CompanionLocal} & Four-way equivalence for local multipliers; signed cancellation on every open set & \(29\) pp & Hexagon \texttt{2612.03551v1}; \textbf{Lean~4 core theorems} (all main algebraic/geometric theorems; cost-\((m+1)\) sharpness via a rank-one matrix family) plus an exact-rational script for small tables and the \(3{,}276\)-row weight table. \\[3pt]
Paper~3~\cite{CompanionBorder} & Border and exact ranks \(B_4=\br_K(T_4)=8\) and \(B_5=\br_K(T_5)=16\) (recovering \(B_3=4\); upgrading~\cite{HanJuKim,HanSong,IltenTeitler}) & \(20\) pp & Hexagon \texttt{2612.03549v1}; \textbf{Lean~4 unconditional} (\(70\) source files across two archives) for \(n=3,4\) and \(n=5\) polynomial-model ranks from raw permanent polynomials and Zariski closure (raw-tensor \(R_K(T_5)=16\) by two-archive composition); computer-free at \(n=3,4\) plus an exact-integer verifier for finite \(n=5\) checks. \\[3pt]
Paper~4~\cite{CompanionBarriers} & Closed transfer, band (\(a\le n-3\)), Young, \((b+1)^m\) polynomial, and flat-limit transfer barriers & \(23\) pp & Hexagon \texttt{2612.03550v1}; \textbf{Lean~4} (\(52\) files) verifies Glynn's upper bound, the bandwidth bounds of Theorem~3 (\(a+3\le n\), excluding the Gaussian critical-scale limit), Lemma~1 (all \(n\ge 3\)), Theorems~5--6, the main flat-limit clauses, and conditional cores of Theorems~2(2) and~4, plus an exact-rational matrix verifier for Lemma~1; closed transfer, Theorem~2(1), ambient \(\mathrm{GL}\)-modules, and Appendix propositions lie outside Lean~4. \\[3pt]
Paper~5~\cite{CompanionAllN} & Explicit \(\chow_K(P_n)/G_n > 1-7.68/\sqrt{n}\) (\(n\ge 2\)) and \(>0.75019\) (\(n\ge 200\)); \(\chow_K(P_6)=32\) & \(41\) pp & Hexagon \texttt{2612.03650v1}; Lean~4 (\(237\) files) verifies the explicit inequalities of warm-up Theorem~3 (\(\chow_K(P_n)\ge D_n\), \(2D_n^2\ge G_n^2\), \(\chow_K(P_6)=32\); excluding its Stirling asymptotic) and a partial analytic/rational core; Theorems~1--2 are proved analytically with an exact-rational Python certificate. \\[3pt]
Paper~6~\cite{CompanionDet} & Unconditional \(\chow_K(\det_n)>2^{n-1}\) (\(n\ge 3\)), \(R_K(\det_n)\gtrsim\frac{3}{2}2^{n-1}\), \(10\le\chow_K(\det_4)\le 12\), \(\perm_{A_4}=12\), and dual Clifford ceiling for \(\perm_n\) & \(26\) pp & Hexagon \texttt{2612.03543v3}; \textbf{Computer-free proofs} (self-contained modulo standard Segre/quadric facts; no Lean~4 formalization) plus an optional exact-arithmetic Python cross-check script. \\[3pt]
\midrule
Comp.~A~\cite{CompanionJu} & All-field exact \(\operatorname{dc}_K(F_{r,d})=r(d-1)+1\) (\(r\ge 3\)), \(\operatorname{sdc}_K\) bounds (exact for \(d\in\{2,3\}\) or \(K\subseteq\RR\), \(\operatorname{char}\neq 2\)), and all-field \(\operatorname{pfc}_K(\perm_3)=3<4=\operatorname{pfc}_K(F_{3,3})\) & \(21\) pp & Hexagon \texttt{2612.04673v1}; \textbf{Computer-free proofs} (arbitrary characteristic for \(\operatorname{dc}_K,\operatorname{pfc}_K\); \(\operatorname{char}\neq 2\) for \(\operatorname{sdc}_K\)) plus an optional exact-arithmetic Python cross-check script. \\[3pt]
Comp.~B~\cite{CompanionQPerm} & Super-exponential \(\log_2\bchow_K(P_n^{(q)})\ge\frac{1}{2}n\log_2 n - \frac{1}{2}n\log_2\log_2 n - O(n)\) and ROABP bounds for all \(q\in K\setminus\{0,\pm 1\}\) & \(15\) pp & Hexagon \texttt{2612.04674v1}; computer-free main theorems and tails plus an exact \(\mathbb{Z}[q]\)-certificate script for \(n=6\) and \(3\le n\le 559\). \\[3pt]
Comp.~C~\cite{CompanionCLL} & Sharp complex joint inequality \(|\perm_n(X)|^2+(c_n^{\mathrm{CLL}}-1)|\det_n(X)|^2\le c_n^{\mathrm{CLL}}\prod_i\|R_i\|_2^2\), equality classification, and mixed Hermitian SOS certificates & \(18\) pp & Hexagon \texttt{2612.04676v1}; self-contained analytic/algebraic proofs plus an exact-rational verifier for Table~1 (\(4\le n\le 10\)) and \(n=3,4\) SOS Gram certificates. \\
\bottomrule
\end{tabular}}
\end{table}

\paragraph{Suggested reading paths.}
Depending on a reader's background, the series admits four natural entry
points after this overview.

\begin{itemize}
  \item \emph{Readers wanting a quick, self-contained entry point (determinant
  vs.\ permanent):} start with the \(26\)-page Paper~6~\cite{CompanionDet},
  whose elementary single-operator telescope proves \(\chow_K(\det_n)>2^{n-1}\)
  in three pages and explains via the dual Clifford lift why \(\perm_n\)
  requires deeper tools.

  \item \emph{Algebraic geometers (border rank and secant varieties):} start
  with the \(20\)-page Paper~3~\cite{CompanionBorder} (\(B_3=4\), \(B_4=8\),
  and \(B_5=16\)), followed by the flattening and certificate barriers of
  Paper~4~\cite{CompanionBarriers}.

  \item \emph{Complexity theorists and combinatorists (explicit lower bounds):}
  start with Section~2 of Paper~5~\cite{CompanionAllN} (the elementary
  \(1/\sqrt{2}\) baseline and \(\chow_K(P_6)=32\)), then its weighted two-arm
  budget, and Paper~2~\cite{CompanionLocal} on local multiplier barriers.

  \item \emph{Readers focused on asymptotic exactness and formalization:} go
  directly from Section~\ref{sec:largen} into the worked \(n=4\) example,
  proof overview, and Parts~I--II of Paper~1~\cite{CompanionLargeN}.
\end{itemize}

\subsection{Four open problems at the boundary}

Although the permanent's Chow rank is now settled for \(2\le n\le 10\) and for
all sufficiently large \(n\), with ratio
\(\chow_K(P_n)/2^{n-1} > 1 - 7.68/\sqrt{n}\) (and \(\ge 1/\sqrt{2}\)) for
every intermediate order, and \(\chow_K(\det_n)>2^{n-1}\) is settled for all
\(n\ge 3\), four crisp problems remain open:

\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Closing the finite gap \(11\le n < N_M\).}
  Does \(\chow_K(P_n)=2^{n-1}\) hold for \emph{every} \(n\ge 2\) over every
  characteristic-zero field \(K\)? Currently \(n=11\) is the smallest open
  order for unrestricted exact Chow rank, and lowering the qualitative
  threshold \(N_M\) of~\cite{CompanionLargeN} to meet an explicit finite
  verification range remains open.
  \item \emph{Border Chow and border tensor ranks for \(n\ge 6\).}
  Does \(\bchow_K(P_n)=\br_K(T_n)=2^{n-1}\) hold for all \(n\ge 6\)? At
  \(n=6\), recursive Koszul flattenings give \(29\le \br_K(T_6)\le 32\)
  (see~\cite{HanJuKim}), while the ordinary exact ranks equal
  \(\chow_K(P_6)=R_K(T_6)=32\)~\cite{CompanionP310,CompanionAllN}. Whether
  even \(B_6=32\) holds is open; for large \(n\), separating or equating
  \(\bchow_K(P_n)\) and \(2^{n-1}\) is wide open.
  \item \emph{Sharp convergence rate in explicit tower-free lower bounds.}
  Theorem~\ref{thm:alln-overview} proves the bound
  \(\chow_K(P_n)/2^{n-1}\ge 1-O(n^{-1/2})\) for all \(n\ge 2\) without tower
  thresholds. Can a purely quantitative all-order argument improve the
  \(O(n^{-1/2})\) deficit to \(o(2^{-n})\) (thereby giving an elementary
  tower-free proof of exact equality \(\chow_K(P_n)=2^{n-1}\) above a small
  explicit \(N_0\))?
  \item \emph{Exact Chow rank of \(\det_4\) and unrestricted growth for \(\det_n\).}
  Does \(\chow_K(\det_4)\) equal \(10\), \(11\), or \(12\) over characteristic
  zero (at most the multilinear tensor rank \(R_{\CC}(\det_4)=\br_{\CC}(\det_4)=12\),
  combining the upper bound of~\cite{JuKimKim,KimJuKim} with the matching lower
  bound of~\cite{HanJuKimBorder})? More
  broadly, can the unrestricted asymptotic ratio
  \(\chow_K(\det_n)/2^{n-1}\ge\frac{3}{2\sqrt{2}}-o(1)\) of~\cite{CompanionDet}
  be lifted toward \(\frac{3}{2}\) or to superexponential growth?
\end{enumerate}

\section*{Provenance}

The author conceived and wrote this expository overview, established its scope
and cross-manuscript structure, independently verified all mathematical
statements, worked examples, and verification boundaries, and holds sole
authorship and full scientific responsibility for the manuscript and its
disclosures. Within this author-directed program, OpenAI Codex and Google
Gemini were used as subordinate assistants for synthesis, cross-manuscript
consistency checks, and exposition editing. Companion Lean~4 libraries and
standalone exact verification scripts for the series are archived at
\begin{center}
\url{https://github.com/2604714984-prog/permanent-chow-rank-artifacts}.
\end{center}

\end{document}